\documentclass[11pt]{article}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.08in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage[backend=biber,style=numeric-comp,sorting=nyt,maxbibnames=99]{biblatex}
\usepackage{xcolor}
\definecolor{paperblue}{HTML}{006F6B}
\definecolor{titleink}{HTML}{18394C}
\usepackage[colorlinks=true,linkcolor=paperblue,citecolor=paperblue,urlcolor=paperblue]{hyperref}
\usepackage[nameinlink,capitalise,noabbrev]{cleveref}
\usepackage{enumitem}
\usepackage{booktabs}

\hypersetup{
  pdftitle={Conjugate fibres, certificate rigidity, and irrationality exponents},
  pdfauthor={Christopher D. Long},
  pdfsubject={Irrationality exponents of algebraic exponential fibres},
  pdfkeywords={irrationality exponent, logarithms of algebraic numbers, interpolation determinants, curve periods, algebraic tori}
}
\setlist{topsep=4pt,itemsep=3pt}
\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb R}
\newcommand{\QQ}{\mathbb Q}
\newcommand{\ZZ}{\mathbb Z}
\newcommand{\NN}{\mathbb Z_{\ge 0}}
\newcommand{\Qbar}{\overline{\mathbb Q}}
\newcommand{\OO}{\mathcal O}

\newcommand{\Gm}{\mathbb G_m}
\newcommand{\Comp}{\Sigma_{\xi}(a,b)}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\ord}{ord}

\DeclareMathOperator{\Nm}{N}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\arctanh}{arctanh}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\crefname{conjecture}{conjecture}{conjectures}
\Crefname{conjecture}{Conjecture}{Conjectures}

\title{Conjugate fibres, certificate rigidity, and irrationality exponents}
\author{Christopher D. Long}
\date{12 December 2026}

\makeatletter
\renewcommand{\maketitle}{%
  \begingroup
  \centering
  {\LARGE\bfseries\color{titleink}Conjugate fibres, certificate rigidity,\\[2pt]
   and irrationality exponents\par}
  \vspace{7pt}
  {\large\@author\par}
  \vspace{2pt}
  {\small\href{https://orcid.org/0009-0002-7614-381X}{ORCID 0009-0002-7614-381X}%
    \quad\textperiodcentered\quad\@date\par}
  \endgroup
}
\makeatother

\AtBeginBibliography{\raggedright}
\begin{document}
\maketitle

\begin{abstract}
Let $\xi$ be real and nonzero, with $e^{a\xi}=b$ for nonzero algebraic
$a,b$.  The scalar determinant bound for its irrationality exponent is
$2d/r$, where $d=[\QQ(a,b):\QQ]$ and $r$ counts the embeddings preserving
the identity.  As the certificate $(a,b)$ varies, we prove that its
invariant fields have a least member under inclusion.  Its degree is
the minimum of $d/r$.  A finite test on the conjugates of one certificate
determines exactly which powers attain this minimum.  We classify degree
one by one-dimensional tori and show that every positive degree occurs.

We identify the threshold of the scalar estimate by optimizing the
approximation and collision terms together.  OpenAI's curve-period
theorem gives the actual exponent two in every case.  For example,
$\log(1+2^{1/n})$ has exponent two and optimal scalar bound $2n$.
\end{abstract}

\noindent\begin{minipage}{\linewidth}
\end{minipage}

\section{Introduction}\label{sec:introduction}

For an irrational real number $x$, its \emph{irrationality exponent} is
\[
 \mu(x)=\sup\left\{\nu>0:
  0<\left|x-\frac pq\right|<q^{-\nu}
  \text{ for infinitely many }p\in\ZZ,
  \ q\in\ZZ_{>0}\right\}.
\]
Dirichlet gives $\mu(x)\ge2$ \cite[Chapter~I]{Cassels1957}, with
equality for algebraic irrationals by Roth's theorem \cite{Roth1955}.

\subsection{The least invariant field}

An \emph{algebraic exponential certificate} for $\xi\in\RR^\times$
is a pair $a,b\in\Qbar^\times$ with $e^{a\xi}=b$.  Fix such a pair.
For $F=\QQ(a,b)$ let $d=[F:\QQ]$ and let $r$ count the embeddings
$\sigma:F\hookrightarrow\CC$ satisfying $e^{\sigma(a)\xi}=\sigma(b)$.
Chudnovsky \cite[Theorems~10.1 and~10.4]{Chudnovsky2026} gives the bound
$\mu(\xi)\le 2d/r$ and identifies $d/r$ as the degree of the field
\[
 K(a,b)=\QQ\bigl(a^2,b+b^{-1},a(b-b^{-1})\bigr).
\]
\begin{theorem}[Least invariant field]\label{thm:least}
Among all certificates $(c,u)$ for $\xi$, the fields $K(c,u)$ have
a least member $K_\xi$ under inclusion.  Its degree is the minimum
of $d/r$ and divides every such ratio.  For each initial pair $(a,b)$
there exists an integer $M\ge1$ such that for all $N\ge1$,
\[
 K(Na,b^N)=K_\xi\quad\Longleftrightarrow\quad M\mid N.
\]
\end{theorem}

\Cref{sec:complexity} proves the theorem and computes $M$ from the
orders of roots of unity among the quotients
$\sigma(b)/b^{\pm1}$ with $\sigma(a)=\pm a$ and the same sign.
Only the algebraic data of one certificate are needed.  For example,
$(\sqrt2,1+\sqrt2)$ has $M=2$.  The nontrivial conjugate of
$1+\sqrt2$ is its negative reciprocal, so even powers remove the sign.

Write $\kappa_{\exp}(\xi)=[K_\xi:\QQ]$.  The scalar estimate has
minimum $2\kappa_{\exp}(\xi)$.  This bound can be arbitrarily large
even though the following consequence of OpenAI's curve-period theorem
gives the same irrationality exponent for every $\xi$ in question.

\subsection{Exact approximation on exponential fibres}

The next result resolves Conjecture~10.1 of the October draft
\cite[Section~10]{LongOctober}.

\begin{theorem}[Algebraic exponential fibres]\label{thm:exact}
If $\xi\in\RR^\times$ admits an algebraic exponential certificate, then
$\xi$ is transcendental and
\[
 \boxed{\mu(\xi)=2.}
\]
In particular, for every $\varepsilon>0$ there exists $Q(\xi,\varepsilon)$
such that
\[
 \left|\xi-\frac pq\right|\ge q^{-2-\varepsilon}
 \qquad(p\in\ZZ,\ q\in\ZZ_{>0},\ q\ge Q(\xi,\varepsilon)).
\]
\end{theorem}

\paragraph{The external theorem.}
Write $\mathcal P$ for the field generated over $\Qbar$ by iterated
integrals of regular algebraic one-forms on smooth affine curves over
$\Qbar$, along piecewise $C^1$ paths with algebraic endpoints.
In the December 12 release, OpenAI proves the implication \cite{OpenAIPeriods}
\begin{equation}\label{eq:period-input}
 x\in\mathcal P\cap\RR,\quad x\notin\QQ
 \quad\Longrightarrow\quad \mu(x)=2.
\end{equation}
The Lean declaration
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/Transcendence/CurvePeriods/ApproximationAndSubspace.lean#L42-L64}{\texttt{CurvePeriods.irrationality\_exponent}}
uses the supremum over exponents with arbitrarily large denominators.
For an irrational real number this gives the definition above, since
each bounded range of positive denominators permits only finitely many
numerators for a fixed exponent.

\begin{lemma}[All logarithm values]\label[lemma]{lem:log-period}
If $z\in\CC$ and $e^z\in\Qbar$, then $z\in\mathcal P$.
\end{lemma}

\begin{proof}
On $\Gm=\operatorname{Spec}\Qbar[T,T^{-1}]$ take the regular form
$T^{-1}dT$ and the smooth path $\gamma(t)=e^{tz}$ for $0\le t\le1$.
Its endpoints $1$ and $e^z$ are algebraic.  The length-one integral is
\[
 \int_\gamma\frac{dT}{T}
 =\int_0^1\frac{\gamma'(t)}{\gamma(t)}\,dt
 =\int_0^1 z\,dt=z.
\]
This is the construction in OpenAI's
\href{https://github.com/openai/math/blob/0a7d702ba75db81ba09de7600adeefcd637588c1/lean/OAI/NumberTheory/Transcendence/Curves/PeriodBasic.lean#L139-L195}{\texttt{Curves.log\_mem\_periodField}}.
The path records the chosen logarithm, even for a loop with $e^z=1$.
\end{proof}

\begin{proof}[Proof of \cref{thm:exact}]
Take $z=a\xi$.  By \cref{lem:log-period}, $z\in\mathcal P$.
Since $a^{-1}\in\Qbar$, we have $\xi=a^{-1}z\in\mathcal P\cap\RR$.
If $\xi$ were algebraic, $z$ would be nonzero algebraic and
Hermite--Lindemann would make $e^z$ transcendental
\cite[Chapter~1]{Baker1975}, contradicting $e^z=b$.
Now apply \eqref{eq:period-input}.  The eventual inequality follows
from the definition of $\mu$.
\end{proof}

\begin{corollary}[Algebraic linear forms in logarithms]\label[corollary]{cor:linear-forms}
For $1\le j\le s$ let $\beta_j\in\Qbar$ and choose any $z_j\in\CC$
with $e^{z_j}\in\Qbar^\times$.  If
$\Lambda=\sum_{j=1}^s\beta_j z_j$ is real and nonzero, then
$\Lambda$ is transcendental and $\mu(\Lambda)=2$.
\end{corollary}

\begin{proof}
The field $\mathcal P$ contains all the $z_j$ by \cref{lem:log-period}
and hence contains $\Lambda$.  By Baker's theorem \cite{Baker1967}, a
nonzero algebraic linear form in logarithms of algebraic numbers has
transcendental value.  Thus $\Lambda$ is irrational and
\eqref{eq:period-input} applies.
\end{proof}

This proves Conjecture~10.2 of \cite{LongOctober}.
Conjecture~10.3 there imposed $|e^{\tau(a)\xi}/\tau(b)|=1$ at every
conjugate place.  \Cref{thm:exact} gives the same conclusion without
any restriction on these quotients.  Both deductions use
\eqref{eq:period-input} as an external theorem.

\subsection{The scalar determinant and its threshold}

The scalar proof below is independent of \eqref{eq:period-input}.
The October~12 draft \cite{LongFirst} gives the bound $2d/r$.
The October~13 draft \cite{LongOctober} treats rigidity, power
saturation and the collision estimate.  Chudnovsky
\cite[Theorems~10.1 and~10.4]{Chudnovsky2026} also proves the bound
and classifies the compatible embeddings.  We make no priority claim
for these overlapping results.  We retain the proof
to identify the loss in the aggregate estimate and to distinguish it
from the optimization over certificates in \cref{thm:least}.
For positive algebraic arguments, Chudnovsky's later construction
\cite[Theorem~1.1 and Corollary~1.2(2)]{ChudnovskyRank2026} uses the rank of the group generated by
conjugate ratios.  It gives, for example, an upper bound of three for
$\log(1+\sqrt2)$, where the optimized scalar estimate gives four.
Related estimates for integer linear forms use the rank of conjugate
tuples \cite[Theorem~1.1]{ChudnovskyTuples2026}.

OpenAI proved $\mu(\pi)=2$ using a separated-weight interpolation
determinant \cite[Theorem~1.1]{OpenAI2026}.  Brown and Liu--Jiang--Zhang
subsequently moved the interpolation centres between fibres of the
exponential coordinate.  Brown proved the rational-logarithm theorem and
provided a Lean~4 formalization \cite[Theorem~A and Section~6]{Brown2026}.
His Proposition~5.1 gives the bound
$\mu(\log\alpha)\le2[\QQ(\alpha):\QQ]$ for positive real algebraic
$\alpha$.  Liu, Jiang, and Zhang proved
\[
  \mu(\log q)=2
  \qquad(q\in\QQ_{>0}\setminus\{1\})
\]
and established the bounded-fibre moving-centre interpolation theorem
that we use below \cite[Theorems~1 and~2]{LiuJiangZhang2026}.  Casper also proves the rational case
\cite[Theorem~1.1]{CasperRational} and obtains the bound four for
positive quadratic arguments \cite{CasperDegree}.  In the general
case, clearing denominators yields an algebraic integer.
To use its norm we estimate the determinant at each embedding of the
certificate field, taking advantage of every conjugate that preserves
the exponential relation.

Litsey's work on Catalan's constant controls mixed determinants under
column perturbations and tracks the energy cost of missing points
\cite[Theorem~5.1 and Proposition~5.10]{Litsey2026}.  Our estimate at a compatible place
optimizes the approximation and collision penalties simultaneously.
We apply this optimization directly to the row-translation and
collision bounds of Liu--Jiang--Zhang.

Naslund drew attention to the quadratic family
\[
 \frac{1}{\sqrt D}\arctanh(t\sqrt D),\qquad t\in\QQ,
\]
in an October~9 post \cite{Naslund2026}.  Casper
\cite[Theorem~1]{CasperQuadratic} proves exponent two for
$\pi/\sqrt r$ with $r$ positive rational, for normalized real
quadratic norm-one logarithms, and for every real branch in the
imaginary quadratic case.  For the exponent-two
results on real quadratic units of norm $\pm1$ and on fixed-$D$
logarithms, see \cite[Corollaries~10.2 and~10.3]{Chudnovsky2026}.
\Cref{sec:classification} gives a converse for scalar complexity one
and treats the branch choices and torsion boundary explicitly.

Fix $\xi\in\RR^\times$ and $a,b\in\Qbar^\times$ with $e^{a\xi}=b$.
Let
\[
 F=\QQ(a,b),\qquad d=[F:\QQ],\qquad
 \Sigma_F=\Hom_{\QQ}(F,\CC),
\]
and define
\begin{equation}\label{eq:compatible-set}
 \Comp=
 \left\{\sigma\in\Sigma_F:
   e^{\sigma(a)\xi}=\sigma(b)\right\}.
\end{equation}
The distinguished inclusion belongs to $\Comp$, so
$1\le r:=|\Comp|\le d$.

\begin{theorem}[Rigid conjugate-fibre bound]\label{thm:main}
Let $\xi\in\RR^\times$ and $a,b\in\Qbar^\times$ satisfy $e^{a\xi}=b$,
and put $F=\QQ(a,b)$ and $d=[F:\QQ]$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item One always has
\[
 \boxed{\mu(\xi)\le2d.}
\]
\item If $F$ has an embedding $\tau:F\hookrightarrow\CC$ satisfying
\[
 \tau(a)=-a,
 \qquad
 \tau(b)=b^{-1},
\]
then $\tau$ is the unique involution with this action and
\[
 \boxed{\mu(\xi)\le d.}
\]
\end{enumerate}
Equivalently, if $r$ denotes the number of compatible embeddings, then
$r\in\{1,2\}$ and
\[
 \boxed{\mu(\xi)\le\frac{2d}{r}.}
\]
More precisely, for every real $\nu>2d/r$ there is
$Q=Q(a,b,\xi,\nu)$ such that
\[
  \left|\xi-\frac pq\right|\ge q^{-\nu}
  \qquad(p\in\ZZ,\ q\in\ZZ_{>0},\ q\ge Q).
\]
In particular, $\mu(\xi)=2$ when $d=1$, or when $d=2$ and the inversion
involution exists.
\end{theorem}

The equality cases in this scalar argument use Hermite--Lindemann and
Dirichlet's theorem.  The key constraint on \cref{thm:main} is the
rigidity of compatibility.  If $e^{c\xi}$ is algebraic for another
nonzero algebraic coefficient $c$, then $c/a\in\QQ^\times$.  Moreover,
every compatible embedding of $F$ sends
\[
 (a,b)\longmapsto(a,b)
 \quad\text{or}\quad
 (a,b)\longmapsto(-a,b^{-1}).
\]
Thus $r\le2$.  Along powers ordered by divisibility,
the ratios $d/r$ decrease to a positive integer
$\kappa_{\exp}(\xi)$, and
\[
 \mu(\xi)\le2\kappa_{\exp}(\xi).
\]
One-dimensional tori classify the case $\kappa_{\exp}(\xi)=1$.
The split torus gives rational logarithms, while a quadratic norm-one
torus gives the $\arctanh/\arctan$ family and its period boundary.

The paper is organized as follows.  \Cref{sec:rigidity} proves the
rigidity theorems.  Sections~\ref{sec:interpolation}--\ref{sec:proof}
prove \cref{thm:main}.  \Cref{sec:complexity} constructs the intrinsic
integer complexity, and \cref{sec:classification} classifies complexity
one.  \Cref{sec:applications} compares the scalar bounds with
the exact exponent, and \cref{sec:directions} discusses the remaining
questions about the determinant method.

\section{Rigidity of algebraic exponential certificates}\label{sec:rigidity}

We use the Gelfond--Schneider theorem in the following standard form:
if $\alpha\in\Qbar\setminus\{0,1\}$ and
$\beta\in\Qbar\setminus\QQ$, then every value of $\alpha^\beta$ is
transcendental; see \cite[Chapter~1]{Baker1975}.

\begin{theorem}[Certificate-line rigidity]\label{thm:certificate-line}
Let $\xi\in\RR^\times$, and suppose
\[
 e^{a\xi}=b,
 \qquad
 e^{c\xi}=u,
 \qquad
 a,b,c,u\in\Qbar^\times.
\]
Then
\[
 \boxed{\frac ca\in\QQ^\times.}
\]
Thus the coefficients of all algebraic exponential certificates for a
fixed $\xi$ lie on one rational line.
\end{theorem}

\begin{proof}
Put $q=c/a\in\Qbar^\times$.  Suppose first that $b\ne1$.  Since
$a\xi$ is a logarithm of $b$,
\[
 u=e^{c\xi}=e^{q a\xi}
\]
is one value of $b^q$.  If $q$ were algebraic irrational,
Gelfond--Schneider would make $u$ transcendental.  Hence $q\in\QQ$.

Suppose now that $b=1$.  Since $a\ne0$ and $\xi\ne0$, there is a
nonzero integer $n$ such that
\[
 a\xi=2\pi i n.
\]
Then
\[
 u=e^{2\pi i n q}
\]
is the value of $(-1)^{2nq}$ obtained from the logarithm
$\log(-1)=\pi i$.  If $q$ were algebraic irrational,
Gelfond--Schneider would again make $u$ transcendental.  Thus
$q\in\QQ^\times$ in all cases.
\end{proof}

\begin{theorem}[Compatible-fibre rigidity]\label{thm:compatible-rigidity}
Let $e^{a\xi}=b$ and $F=\QQ(a,b)$ as above.  If
$\sigma:F\hookrightarrow\CC$ is compatible, then
\[
 \boxed{
  (\sigma(a),\sigma(b))=(a,b)
  \quad\text{or}\quad
  (\sigma(a),\sigma(b))=(-a,b^{-1}).}
\]
The first possibility is the distinguished inclusion.  The second, if it
occurs, is a unique involution in $\Aut(F/\QQ)$.  In particular,
\[
 \boxed{r\in\{1,2\}.}
\]
\end{theorem}

\begin{proof}
Put $q=\sigma(a)/a$.  If $b\ne1$, compatibility gives
\[
 \sigma(b)=e^{\sigma(a)\xi}=e^{q a\xi},
\]
so the same Gelfond--Schneider argument as in
\cref{thm:certificate-line} gives $q\in\QQ^\times$.  If $b=1$, write
$a\xi=2\pi i n$ and $\sigma(a)\xi=2\pi i m$ with nonzero integers
$m,n$; then $q=m/n\in\QQ^\times$.

Extend $\sigma$ to an automorphism $g$ of a normal closure of $F$.
Such an extension exists by the standard extension theorem for field
embeddings \cite[Proposition~7.4]{MilneFields}.  If $N$
is the finite order of $g$, then
\[
 a=g^N(a)=q^N a.
\]
Hence $q^N=1$.  Since $q\in\QQ^\times$, one has $q=1$ or $q=-1$.

If $q=1$, compatibility gives $\sigma(a)=a$ and $\sigma(b)=b$, so
$\sigma$ fixes the generators of $F$ and is the distinguished
inclusion.  If $q=-1$, then
\[
 \sigma(a)=-a,
 \qquad
 \sigma(b)=e^{-a\xi}=b^{-1}.
\]
These values on the generators determine at most one embedding.  Its
image is contained in $F$, so it is an automorphism of $F$; applying it
twice fixes both generators, hence it is an involution.
\end{proof}

\begin{remark}[Why a second compatible fibre occurs]
\label[remark]{rem:complex-conjugation}
Because $\xi$ is real, complex conjugation is always a compatible
embedding:
\[
 e^{\overline a\,\xi}=\overline b.
\]
By \cref{thm:compatible-rigidity}, either
$\overline a=a$ and $\overline b=b$, in which case the distinguished
certificate field is real, or
$\overline a=-a$ and $\overline b=b^{-1}$, in which case $a$ is purely
imaginary and $|b|=1$.  Thus nonreal certificates obtain their second
compatible fibre from complex conjugation.  For real certificates, a
second fibre can only come from a real inversion involution; in the
complexity-one case this is necessarily a real quadratic involution.
\end{remark}

\begin{corollary}\label[corollary]{cor:integer-ratio}
For every certificate, the ratio $d/r$ is a positive integer.  More
precisely, if $r=1$ then $d/r=d$, while if $r=2$ and $\tau$ is the
inversion involution, then
\[
 \frac dr=\frac d2=[F^\tau:\QQ].
\]
\end{corollary}

\begin{proof}
Only the case $r=2$ requires comment.  Then $\tau$ is a nontrivial
involution of $F$, so $[F:F^\tau]=2$.
\end{proof}

\section{The interpolation input}\label{sec:interpolation}

We use the bounded-fibre interpolation theorem of Liu--Jiang--Zhang
\cite[Theorem~2]{LiuJiangZhang2026}.  It was Theorem~9 in version~2.
All numbered references here to that paper use version~3.  Fix
positive rational weights
\[
 W=(w_0,w_1,\ldots,w_m),\qquad
 V=(v_0,w_1/\theta,\ldots,w_m/\theta),
 \qquad 0<\theta<1.
\]
Let $\mathcal P_W(H)$ be the span of the monomials $Y^hX^\alpha$ with
\[
 w_0h+\sum_{i=1}^m w_i\alpha_i\le H,
\]
and let $\mathcal J_V(H)$ be the quotient of
$\CC[[t,u_1,\ldots,u_m]]$ retaining precisely the monomials
$t^su^\beta$ with
\[
 v_0s+\frac1\theta\sum_{i=1}^m w_i\beta_i<H.
\]

\begin{theorem}[Bounded-fibre moving-centre interpolation]\label{thm:MI}
Fix $m,K\ge1$, $1\le\varkappa\le K$, positive rational $w_0,v_0,\theta$ with
$0<\theta<1$ such that
\begin{equation}\label{eq:MI-volume}
 K\left(\frac{w_0}{v_0}\right)\theta^m<1,
 \qquad \varkappa\theta^m<1.
\end{equation}
There are successive lower thresholds for the positive rational weights
$w_1,\ldots,w_m$, independent of the interpolation centres, with the
following property.  Let
\[
 (y_j,c_{j1},\ldots,c_{jm})\in\CC^\times\times\CC^m,
 \qquad 0\le j<K,
\]
assume that at most $\varkappa$ indices have a given value of $y_j$, and
assume that
\begin{equation}\label{eq:fibre-separation}
 j\ne\ell,\ y_j=y_\ell
 \quad\Longrightarrow\quad
 c_{ji}\ne c_{\ell i}\quad(1\le i\le m).
\end{equation}
Then, for every sufficiently large admissible degree $H$, the map
\[
 \mathcal P_W(H)\longrightarrow
 \bigoplus_{j=0}^{K-1}\mathcal J_V(H)
\]
obtained by substituting
\[
 Y=y_j(1+t),\qquad
 X_i=c_{ji}+u_i+\log(1+t)
\]
is onto.  The divisibility modulus for $H$ depends only on the weights;
the eventual threshold may depend on the centres.
\end{theorem}

The proof in \cite[Section~2]{LiuJiangZhang2026} uses a local intersection-length
estimate, separated weights, a curve inequality, an ordinary blow-up,
and Serre vanishing.  Brown's general-fibre
theorem \cite[Theorem~2.1]{Brown2026} assumes $K\theta^m<1$ in addition
to the first inequality in \eqref{eq:MI-volume}.  This suffices for our
choice $\varkappa=K$.  The formulation above also records the improvement
available when the largest fibre is smaller than $K$.  See also
\cite[Theorem~5.1]{Chudnovsky2026}.  We use the uniform row translation
and Taylor coefficient bounds from \cite[Lemmas~8 and~9]{LiuJiangZhang2026}.

\subsection{Parameters}

The optimized collision-energy estimate permits a particularly simple
parameter choice.

\begin{lemma}[Soft-gap parameters]\label[lemma]{lem:parameters}
Let $d,r$ be positive integers and let $\nu>2d/r$.  There are rational
numbers $\chi,\theta,B,C$ satisfying
\begin{equation}\label{eq:param-soft}
 0<\chi<1,
 \qquad \theta=\chi^2,
 \qquad C=\chi^{-1},
 \qquad \theta<B<\chi,
\end{equation}
and
\begin{equation}\label{eq:param-gap}
 g:=r\nu(B-\theta)-d(1-\theta)>0.
\end{equation}
In particular,
\begin{equation}\label{eq:param-consequences}
 C\theta=\chi<1,
 \qquad CB=\frac B\chi<1,
 \qquad \frac{C\theta}{B}=\frac\chi B>1,
 \qquad B^2<\theta.
\end{equation}
\end{lemma}

\begin{proof}
Since $r\nu>2d$, one may choose a rational $\chi\in(0,1)$ sufficiently
close to $1$ that
\[
 r\nu\chi>d(1+\chi).
\]
This is equivalent to
\[
 \chi^2+\frac{d}{r\nu}(1-\chi^2)<\chi.
\]
Choose a rational number $B$ strictly between the two sides, and put
$\theta=\chi^2$ and $C=\chi^{-1}$.  Then
\[
 r\nu(B-\theta)>d(1-\theta),
\]
which is \eqref{eq:param-gap}; all statements in
\eqref{eq:param-consequences} are immediate.
\end{proof}

For a positive integer $m$, set
\begin{equation}\label{eq:dimension-parameters}
 K=\lfloor C^m\rfloor,
 \qquad w_0=B^{-m},
 \qquad v_0=2K\theta^m w_0.
\end{equation}
Then
\begin{equation}\label{eq:parameter-limits}
 K\left(\frac{w_0}{v_0}\right)\theta^m=\frac12,
 \qquad K\theta^m\longrightarrow0,
 \qquad \frac K{w_0}\longrightarrow0,
 \qquad v_0\longrightarrow\infty,
 \qquad \frac m{v_0}\longrightarrow0.
\end{equation}
Indeed, for all sufficiently large $m$,
\[
 K\theta^m\le(C\theta)^m=\chi^m,
 \qquad
 \frac K{w_0}\le(CB)^m=\left(\frac B\chi\right)^m,
\]
while $K\ge C^m/2$ gives
\[
 v_0\ge\left(\frac{C\theta}{B}\right)^m
      =\left(\frac\chi B\right)^m.
\]

\section{The number-field determinant}\label{sec:determinant}

Fix the data of \cref{thm:main}, and suppose for contradiction that
there is a real $\nu>2d/r$ for which
\begin{equation}\label{eq:good-approximations}
 \left|\xi-\frac pq\right|\le q^{-\nu}
\end{equation}
holds for arbitrarily large positive integers $q$.  Replacing $\nu$ by
a slightly smaller rational number still larger than $2d/r$, we may
assume that $\nu$ is rational.

Choose the parameters of \cref{lem:parameters}.  Fix a rational
truncation parameter
\begin{equation}\label{eq:Phi}
 \Phi>\frac2\theta.
\end{equation}
We shall first take $m$ large, then choose $m$ approximations
\[
 x_i=\frac{p_i}{q_i},\qquad
 \left|\xi-x_i\right|\le q_i^{-\nu},
 \qquad w_i=\lceil\log q_i\rceil,
 \qquad 1\le i\le m,
\]
successively.  The denominators are taken large enough that $x_i\ne0$,
$|x_i|\le|\xi|+1$, and the weights meet the successive thresholds in
\cref{thm:MI}.  This is possible because those thresholds are
independent of the centres.

Use the centres
\begin{equation}\label{eq:centres}
 y_j=b^j,\qquad c_{ji}=ja x_i,
 \qquad 0\le j<K,\quad1\le i\le m.
\end{equation}
We apply \cref{thm:MI} with $\varkappa=K$.  The second inequality in
\eqref{eq:MI-volume} holds for large $m$ by $K\theta^m\to0$.  If
$y_j=y_\ell$ and $j\ne\ell$, then
\[
 c_{ji}-c_{\ell i}=(j-\ell)a x_i\ne0
\]
for every $i$, so \eqref{eq:fibre-separation} holds.  Thus the same
argument covers roots of unity and non-torsion values of $b$.

Set
\begin{equation}\label{eq:truncations}
 T_i=\left\lceil\frac{\Phi w_i}{v_0}\right\rceil,
 \qquad
 G_i(t)=\sum_{1\le k<T_i}\frac{(-1)^{k+1}}{k}t^k,
 \qquad
 L_i=\lcm(1,\ldots,T_i-1),
\end{equation}
where an empty sum and empty least common multiple are interpreted as
$0$ and $1$.  Because $v_0T_i>w_i/\theta$, replacing $\log(1+t)$ by
$G_i(t)$ is an invertible filtered change on every retained jet packet
\cite[Section~4]{LiuJiangZhang2026}.

For an admissible degree $H$, use the monomials
\[
 P=Y^hX^\alpha,
 \qquad w_0h+\sum_iw_i\alpha_i\le H,
\]
as columns, and use the triples
\[
 \varrho=(j,s,\beta),\qquad
 0\le j<K,
 \qquad v_0s+\frac1\theta\sum_iw_i\beta_i<H,
\]
as rows.  The matrix entry is
\begin{equation}\label{eq:matrix-entry}
 [t^su^\beta]\,
 b^{jh}(1+t)^h
 \prod_{i=1}^m(ja x_i+G_i(t)+u_i)^{\alpha_i}.
\end{equation}
For every sufficiently large admissible $H$, interpolation supplies a
nonzero square minor $\Delta_H\in F^\times$ containing every row.  Let
$M=M_H$ be its size, and put
\begin{equation}\label{eq:bbar}
 \bar\beta_H=\frac1{MH}
 \sum_{\varrho=(j,s,\beta)}\sum_iw_i\beta_i.
\end{equation}
The row volume and its first transverse moment will both be useful.

\begin{lemma}[Row volume and first moment]\label[lemma]{lem:row-moment}
As $H\to\infty$ through admissible degrees,
\begin{equation}\label{eq:row-asymptotic}
 M\ge
 \frac{K\theta^mH^{m+1}}
 {(m+1)!v_0\prod_iw_i},
 \qquad
 M\sim
 \frac{K\theta^mH^{m+1}}
 {(m+1)!v_0\prod_iw_i},
\end{equation}
and
\begin{equation}\label{eq:row-first-moment}
 \bar\beta_H=\frac{m}{m+2}\theta+O(H^{-1}),
 \qquad 0\le\bar\beta_H\le\theta.
\end{equation}
The implied constant depends only on the fixed weights.
\end{lemma}

\begin{proof}
Put
\[
 q_0=v_0,
 \qquad q_i=\frac{w_i}{\theta}\quad(1\le i\le m),
\]
and let
\[
 \mathcal R_H=
 \left\{n=(n_0,\ldots,n_m)\in\NN^{m+1}:
       \sum_{i=0}^m q_i n_i<H\right\}.
\]
The row set is the product of $\{0,\ldots,K-1\}$ with
$\mathcal R_H$.  The unit cubes based at the points of $\mathcal R_H$
cover the simplex
\[
 \left\{x\in\RR_{\ge0}^{m+1}:\sum_iq_ix_i<H\right\},
\]
which gives the lower bound in \eqref{eq:row-asymptotic}.  Comparing the
same cubes with the two parallel simplices obtained by shifting the
boundary by the fixed amount $\sum_iq_i$ gives
\[
 \#\mathcal R_H
 =\frac{H^{m+1}}{(m+1)!\prod_{i=0}^m q_i}+O(H^m).
\]
The same comparison, now with the linear functions $q_i x_i$, gives
\[
 \sum_{n\in\mathcal R_H}q_i n_i
 =\frac{H^{m+2}}{(m+2)!\prod_{j=0}^m q_j}+O(H^{m+1})
 \qquad(0\le i\le m).
\]
Since
\[
 \sum_iw_i\beta_i
 =\theta\sum_{i=1}^m q_i n_i,
\]
dividing the corresponding first-moment asymptotic by
$H\#\mathcal R_H$ gives
$m\theta/(m+2)+O(H^{-1})$.  Finally, every row satisfies
$w\beta<\theta H$, which gives the stated upper bound.
\end{proof}

\begin{remark}[Limiting row distribution]\label[remark]{rem:row-beta}
Under uniform counting of rows, the normalized transverse weight
$w\beta/(\theta H)$ converges to the $\operatorname{Beta}(m,2)$
distribution.  Equation \eqref{eq:row-first-moment} is its first moment.
\end{remark}

\subsection{Algebraic-integral clearing and the norm inequality}

Choose an integer $D_0\ge1$ such that
\[
 D_0a,\ D_0b\in\OO_F.
\]
Put
\[
 \mathfrak D_H=\prod_{i=1}^mL_i^{\lfloor H/w_i\rfloor}.
\]
Scale the column $(h,\alpha)$ and the row $(j,s,\beta)$ by
\begin{equation}\label{eq:scales}
 C_{h,\alpha}=D_0^{(K-1)h}\prod_i(D_0q_i)^{\alpha_i},
 \qquad
 S_{j,s,\beta}=\mathfrak D_H\prod_i(D_0q_i)^{-\beta_i}.
\end{equation}

\begin{lemma}[Norm lower bound]\label[lemma]{lem:norm}
Let $\Lambda=4\log2$ and $w_*=\min_iw_i$.  Define
\begin{equation}\label{eq:Ear}
 E_{\mathrm{ar}}=
 \frac{\Lambda\Phi m}{v_0}
 +\Lambda\sum_{i=1}^m\frac1{w_i}
 +\frac{\theta+\log D_0}{w_*}
 +\frac{(K-1)\log D_0}{w_0}.
\end{equation}
Then
\begin{equation}\label{eq:norm-inequality}
 0\le
 \sum_{\sigma\in\Sigma_F}
 \frac{\log|\sigma(\Delta_H)|}{MH}
 +d\bigl(1-\bar\beta_H+E_{\mathrm{ar}}\bigr).
\end{equation}
\end{lemma}

\begin{proof}
The entry obtained from \eqref{eq:matrix-entry} after the row and column
scalings is zero unless $\beta\le\alpha$.  Otherwise it equals
\begin{align*}
 &\mathfrak D_H(D_0b)^{jh}D_0^{(K-1-j)h}
 \binom\alpha\beta[t^s](1+t)^h\\
 &\hspace{25mm}\cdot
 \prod_{i=1}^m
 \bigl(j(D_0a)p_i+D_0q_iG_i(t)\bigr)^{\alpha_i-\beta_i}.
\end{align*}
The denominator contributed by the $i$th truncated logarithm divides
$L_i^{\alpha_i-\beta_i}$, and
$\alpha_i-\beta_i\le\lfloor H/w_i\rfloor$.  Hence every scaled entry
belongs to $\OO_F$.  The scaled determinant
\[
 \widetilde\Delta_H
 =\Delta_H\prod_{\text{columns}}C_{h,\alpha}
             \prod_{\text{rows}}S_{j,s,\beta}
\]
is therefore a nonzero algebraic integer.  Consequently
\[
 1\le|\Nm_{F/\QQ}(\widetilde\Delta_H)|
 =\prod_{\sigma\in\Sigma_F}|\sigma(\widetilde\Delta_H)|;
\]
the norm formula counts complex embeddings separately
\cite[Chapter~I, Proposition~2.6]{Neukirch1999}.

The least-common-multiple estimate of
\cite[Lemma~3.1]{OpenAI2026}, applied as in
\cite[Lemmas~6 and~7]{LiuJiangZhang2026}, gives
\[
 \frac{\log\mathfrak D_H}{H}
 \le\frac{\Lambda\Phi m}{v_0}
    +\Lambda\sum_i\frac1{w_i}.
\]
Every selected column satisfies
\[
 \sum_i\alpha_i\log q_i\le H,
 \qquad |\alpha|\le\frac H{w_*},
 \qquad h\le\frac H{w_0}.
\]
Moreover, since $0\le w_i-\log q_i<1$,
\[
 \sum_{\text{rows}}\sum_i\beta_i\log q_i
 \ge MH\bar\beta_H-\frac{MH\theta}{w_*}.
\]
The negative row contribution involving $\log D_0$ may be discarded.
Thus the logarithm of the total scaling factor, divided by $MH$, is at
most $1-\bar\beta_H+E_{\mathrm{ar}}$.  Taking logarithms of the norm
inequality proves \eqref{eq:norm-inequality}.
\end{proof}

\section{Archimedean determinant estimates}\label{sec:analytic}

Set
\[
 C_a=\max_{\sigma\in\Sigma_F}\max\{1,|\sigma(a)|\},
 \qquad
 C_b=\max_{\sigma\in\Sigma_F}\max\{1,|\sigma(b)|\},
 \qquad X=|\xi|+1.
\]
All constants in this section are uniform over the finite set
$\Sigma_F$.  The verification below is included to make explicit that
neither the row translation nor the collision argument requires real
centres or distinct multiplicative fibres.  Reality enters only through
the common rational approximants to $\xi$; repeated fibres are handled
solely by the interpolation theorem that supplies the full-row minor.

\subsection{Compatible embeddings}

For $\sigma\in\Comp$, define
\[
 z_j(t)=j\sigma(a)\xi+\log(1+t),
 \qquad
 \epsilon_{ji}=j\sigma(a)(x_i-\xi),
 \qquad
 \tau_i(t)=G_i(t)-\log(1+t).
\]
Compatibility gives the exact identities
\begin{equation}\label{eq:compatible-identities}
 e^{z_j(t)}=\sigma(b)^j(1+t),
 \qquad
 j\sigma(a)x_i+G_i(t)+u_i
 =z_j(t)+u_i+\epsilon_{ji}+\tau_i(t).
\end{equation}
For a selected column $P=Y^hX^\alpha$ and a multi-index $\lambda$, let
\[
 f_{\lambda,P}(z)
 =[u^\lambda]P(e^z,z+u_1,\ldots,z+u_m)
 =\binom\alpha\lambda e^{hz}z^{|\alpha|-|\lambda|},
\]
with the convention that this is zero unless $\lambda\le\alpha$.
Expanding \eqref{eq:compatible-identities} gives the same exact row
translation as in \cite[Lemma~8]{LiuJiangZhang2026}:
\begin{align}\label{eq:row-translation}
 \operatorname{row}_{j,s,\beta}^{\sigma}
 ={}&\sum_{\substack{\lambda\ge\beta\\w\lambda\le H}}
 \binom\lambda\beta
 \sum_{0\le e\le\lambda-\beta}
 \binom{\lambda-\beta}{e}
 \epsilon_j^{\lambda-\beta-e}\\
 &\quad\cdot\sum_{k=0}^s
 [t^k]\prod_i\tau_i(t)^{e_i}
 \bigl([t^{s-k}]f_{\lambda,P}(z_j(t))\bigr)_P.
 \nonumber
\end{align}
Here and below $w\lambda=\sum_iw_i\lambda_i$.

Since
\[
 |\epsilon_{ji}|
 \le KC_aq_i^{-\nu}
 \le KC_ae^{\nu}e^{-\nu w_i},
\]
and a nonzero tail coefficient in \eqref{eq:row-translation} uses
$we<H/\Phi$, every scalar multiplying a translated test row is bounded
by
\begin{equation}\label{eq:translation-scalar}
 \exp\{-\nu w(\lambda-\beta)+HE_{\mathrm{tr}}\},
\end{equation}
where one may take
\begin{equation}\label{eq:Etr}
 E_{\mathrm{tr}}
 =\frac\nu\Phi+\frac{\log2}{v_0}
 +\frac{\log4+\log(2KC_a)+\nu}{w_*}.
\end{equation}

Choose
\[
 R=100K(1+C_a|\xi|).
\]
On $|t|\le1/2$, every $z_j(t)$ lies in $|z|<R/2$.  We use the
Taylor-collision argument of \cite[Lemma~9]{LiuJiangZhang2026}; see
also \cite{Laurent2000} for its interpolation-determinant form.  Put
\begin{equation}\label{eq:Ehol}
 E_{\mathrm{hol}}
 =\frac R{w_0}+\frac{\log2}{v_0}
  +\frac{\log(2R)}{w_*},
 \qquad c=\frac{\log2}{4}.
\end{equation}
Let
\[
 S=\sum_iw_i.
\]
The following elementary estimate is the soft replacement for the usual
low/high transverse-index dichotomy.

\begin{lemma}[Collision-energy optimization]\label[lemma]{lem:collision-energy}
Let $(n_\lambda)_{\lambda\in\NN^m}$ be finitely supported nonnegative
real numbers with $\sum_\lambda n_\lambda=M$.  For every $U>0$,
\begin{equation}\label{eq:soft-energy}
 c\sum_\lambda n_\lambda^2
 +\nu\sum_\lambda w\lambda\,n_\lambda
 \ge
 \nu UHM-
 \frac{\nu^2}{4c}
 \sum_\lambda(UH-w\lambda)_+^2.
\end{equation}
Moreover,
\begin{equation}\label{eq:lattice-second-moment}
 \sum_{\lambda\in\NN^m}(UH-w\lambda)_+^2
 \le
 \frac{2(UH+S)^{m+2}}{(m+2)!\prod_iw_i}.
\end{equation}
\end{lemma}

\begin{proof}
For every $e\ge0$ and $n\ge0$, completion of the square gives
\[
 cn^2+\nu en
 \ge
 \nu UHn-\frac{\nu^2}{4c}(UH-e)_+^2.
\]
Summing with $e=w\lambda$ proves \eqref{eq:soft-energy}.  If
$x\in\lambda+[0,1]^m$, then
\[
 UH+S-wx\ge UH-w\lambda.
\]
Integration over the unit cubes therefore gives
\[
 \sum_\lambda(UH-w\lambda)_+^2
 \le
 \int_{\RR_{\ge0}^m}(UH+S-wx)_+^2\,dx.
\]
After the change of variables $y_i=w_ix_i$, the last integral equals the
right side of \eqref{eq:lattice-second-moment}.
\end{proof}

\begin{lemma}[Optimized compatible-place estimate]\label[lemma]{lem:compatible}
There is a nonnegative quantity $\delta_H\to0$, independent of
$\sigma\in\Comp$ and of the selected full-row minor, such that for every
$U>0$,
\begin{align}\label{eq:compatible-bound-general}
 \frac{\log|\sigma(\Delta_H)|}{MH}
 \le{}& E_{\mathrm{tr}}+E_{\mathrm{hol}}+\delta_H
 -\nu(U-\bar\beta_H)\\
 &+\frac{\nu^2v_0}{2cK\theta^m(m+2)}
       \left(U+\frac SH\right)^{m+2}.
 \nonumber
\end{align}
Define
\begin{equation}\label{eq:Um-alpha}
 U_m=
 \left(\frac{2cK\theta^m}{\nu v_0}\right)^{1/(m+1)},
 \qquad
 \alpha_m=\frac{m+1}{m+2}U_m.
\end{equation}
Then, for all sufficiently large $H$,
\begin{equation}\label{eq:compatible-bound}
 \frac{\log|\sigma(\Delta_H)|}{MH}
 \le
 E_{\mathrm{tr}}+E_{\mathrm{hol}}+\delta_H
 +\frac{\nu S}{H}
 -\nu(\alpha_m-\bar\beta_H).
\end{equation}
For the parameters in \eqref{eq:dimension-parameters},
\begin{equation}\label{eq:Um-limit}
 U_m=\left(\frac{cB^m}{\nu}\right)^{1/(m+1)},
 \qquad \alpha_m\longrightarrow B.
\end{equation}
\end{lemma}

\begin{proof}
The row expansion \eqref{eq:row-translation} has only polynomially many
terms in $H$ for each row.  Choose one translated row from each original
row and let $n_\lambda$ be the number chosen with transverse index
$\lambda$.  Expanding the entire functions $f_{\lambda,P}$ in Taylor
series in $z/R$, any nonzero determinant contribution uses distinct
Taylor degrees within each fixed $\lambda$-group.  Hence
\begin{equation}\label{eq:collision-term}
 |\det T|
 \le\exp\left\{-c\sum_\lambda n_\lambda^2
 +MH(E_{\mathrm{hol}}+o(1))\right\}.
\end{equation}
To see explicitly why no reality or distinct-fibre hypothesis is hidden
here, write
\[
 f_{\lambda,P}(z)=\sum_{d\ge0}c_{\lambda,d,P}(z/R)^d.
\]
The coefficient vector $(c_{\lambda,d,P})_P$ is independent of the
centre index $j$ and of the row order $s$; all dependence on the complex
point $z_j(t)$ occurs in a scalar coefficient.  Hence two selected rows
with the same pair $(\lambda,d)$ are proportional in the corresponding
determinant term, which is the sole source of the collision saving.
Cauchy's estimate is taken on the complex disk $|z|\le R$, so the
argument is indifferent to whether the points $j\sigma(a)\xi$ are real
or imaginary.  It also does not require distinct multiplicative fibres.
Indeed, if $\sigma(b)^j=\sigma(b)^\ell$ with $j\ne\ell$, then
\[
 z_j(0)-z_\ell(0)=(j-\ell)\sigma(a)\xi\ne0,
\]
although this additive distinctness is not used in the determinant
cancellation.  This is the collision estimate of
\cite[Lemma~9]{LiuJiangZhang2026}; its proof is uniform in the
columns and depends on the centres only through the radius $R$.
Indeed $|c_{\lambda,d,P}|\le\exp(HR/w_0)(2R)^{H/w_*}$.
Cauchy's estimate on $|t|=1/2$ contributes at most
$2^{H/v_0}2^{-d}$ per row.  Retain $2^{-d/2}$ for summation over
$d$ and use $\sum d\ge n_\lambda(n_\lambda-1)/2$ within each group
on the other half.  This gives $c=\log 2/4$, with the linear term
and the determinant expansion cost $O(M\log M)=o(MH)$.

Multiplying the row scalars in \eqref{eq:translation-scalar} and using
\[
 \sum_{\text{rows}}w\beta=MH\bar\beta_H
\]
shows that the chosen determinant contribution is at most
\begin{align*}
 \exp\{&MH(E_{\mathrm{tr}}+E_{\mathrm{hol}}+o(1))
       +\nu MH\bar\beta_H\\
      &\hspace{24mm}
       -\nu\sum_\lambda w\lambda\,n_\lambda
       -c\sum_\lambda n_\lambda^2\}.
\end{align*}
Apply \cref{lem:collision-energy}, then use the lower bound for $M$ in
\eqref{eq:row-asymptotic}.  This gives
\eqref{eq:compatible-bound-general}.  The total number of multilinear
expansion terms is polynomial in $H$ to the power $M$, so its logarithm
is $o(MH)$ and is absorbed into $\delta_H$.

For large $H$, take $U=U_m-S/H>0$.  The defining equation for $U_m$
gives
\[
 \frac{\nu^2v_0}{2cK\theta^m(m+2)}U_m^{m+2}
 =\frac{\nu U_m}{m+2}.
\]
Substitution proves \eqref{eq:compatible-bound}.  Finally,
$v_0=2K\theta^mw_0$ and $w_0=B^{-m}$ give
\eqref{eq:Um-limit}.
\end{proof}

\begin{corollary}[Full-Pl\"ucker analytic bound]\label[corollary]{cor:plucker-analytic}
Let $\mathbf P_H^\sigma$ be the vector of all maximal minors of the
conjugate interpolation matrix at $\sigma\in\Comp$.  For every fixed
$1\le p\le\infty$ there is a nonnegative quantity
$\delta_{H,p}\to0$, uniform in $\sigma\in\Comp$, such that
\begin{equation}\label{eq:plucker-bound}
 \frac1{MH}\log\|\mathbf P_H^\sigma\|_{\ell^p}
 \le
 E_{\mathrm{tr}}+E_{\mathrm{hol}}+\delta_{H,p}
 +\frac{\nu S}{H}
 -\nu(\alpha_m-\bar\beta_H).
\end{equation}
\end{corollary}

\begin{proof}
The preceding proof is uniform in the selected maximal minor.  If
$N_H=\dim\mathcal P_W(H)$, then the number of maximal minors is at most
$2^{N_H}$.  Here $N_H=O(H^{m+1})$, while $MH\asymp H^{m+2}$, so passing
from the largest coordinate to any fixed $\ell^p$-norm costs
$o(MH)$ in the logarithm.
\end{proof}

\begin{remark}[Water-filling profile and stability]\label[remark]{rem:water-filling}
The proof retains an exact stability remainder.  For $w\lambda<UH$,
\begin{align*}
 &cn_\lambda^2+\nu w\lambda\,n_\lambda-\nu UHn_\lambda
 +\frac{\nu^2}{4c}(UH-w\lambda)^2\\
 &\qquad=
 c\left(n_\lambda-\frac{\nu}{2c}(UH-w\lambda)\right)^2.
\end{align*}
Thus a contribution close to the optimized bound must have occupancy
close to the truncated affine profile
\[
 n_\lambda\approx\frac{\nu}{2c}(UH-w\lambda)_+.
\]
For clarity, the relaxation that keeps only the total mass $M$
has a matching upper bound on its minimum.  Take
$p_\lambda=\nu(U_mH-w\lambda)_+/(2c)$.  Integrating over the same
unit cubes as in \cref{lem:collision-energy} gives
\[
 \sum_\lambda p_\lambda
 =\frac{\nu(U_m H)^{m+1}}{2c(m+1)!\prod_iw_i}+O(H^m)
 =M+O(H^m).
\]
The last equality uses \eqref{eq:row-asymptotic} and the definition of
$U_m$.  Rescaling to mass $M$ changes each positive entry by $O(1)$.
The squared errors therefore sum to $O(H^m)$.  The unit-cube estimate
for the second moment in \eqref{eq:lattice-second-moment} is sharp up
to $O(H^{m+1})$, by the reverse bound with $UH$ in place of $UH+S$.
The completed square at $U=U_m$ now gives minimum energy
$\nu\alpha_m MH+o(MH)$.  This argument concerns unrestricted
occupancies and asserts no realization by a determinant term.
\end{remark}

\begin{remark}[Robustness of the collision constant]
The precise value $c=\log2/4$ is irrelevant to the limiting threshold.
If the collision estimate in auxiliary dimension $m$ has coefficient
$c_m>0$ and $\log c_m=o(m)$, then
\[
 U_m=B\exp\left(\frac{\log(c_m/(\nu B))}{m+1}\right)
 \longrightarrow B.
\]
Thus any positive collision saving whose deterioration is subexponential
in $m$ leads to the same scalar threshold.
\end{remark}

\begin{remark}[Continuum compatibility of the incidence condition]
At the continuum level, the bare condition $\lambda\ge\beta$ is not
expected to create a leading-order gain.  After summing over the row
order $s$, the scaled row density on the $\theta$-simplex is proportional
to $\theta-\sum_i x_i$, while the water-filling density on the
$U$-simplex is proportional to $U-\sum_i y_i$.  The radial dilation
$y=(U/\theta)x$ carries one profile to a constant multiple of the other
and satisfies $y_i\ge x_i$ when $U>\theta$.  Any further improvement
must therefore use the detailed column incidence, determinant
cancellation, or a non-scalar arithmetic input.
\end{remark}

\subsection{The remaining embeddings}

At an incompatible embedding no approximation gain is available, but
none is needed.  A direct Cauchy estimate gives a normalized cost that
can be made arbitrarily small by the separated parameter choices.

\begin{lemma}[Crude estimate at every embedding]\label[lemma]{lem:crude}
For every $\sigma\in\Sigma_F$,
\begin{equation}\label{eq:crude-bound}
 \frac{\log|\sigma(\Delta_H)|}{MH}
 \le E_{\mathrm{bad}}+\frac{\log M}{2H},
\end{equation}
where
\begin{equation}\label{eq:Ebad}
 E_{\mathrm{bad}}
 =\frac{K\log C_b+\log(3/2)}{w_0}
 +\frac{\log\bigl(2(1+KC_aX+\log2)\bigr)}{w_*}
 +\frac{\log2}{v_0}.
\end{equation}
\end{lemma}

\begin{proof}
The conjugate of \eqref{eq:matrix-entry} is zero unless
$\beta\le\alpha$.  Otherwise it is
\[
 \sigma(b)^{jh}\binom\alpha\beta[t^s](1+t)^h
 \prod_i(j\sigma(a)x_i+G_i(t))^{\alpha_i-\beta_i}.
\]
On $|t|=1/2$ we have $|G_i(t)|\le\log2$, while
$|x_i|\le X$, $j<K$, $s\le H/v_0$, $h\le H/w_0$, and
$|\alpha|\le H/w_*$.  Cauchy's estimate and
$\binom\alpha\beta\le2^{|\alpha|}$ therefore bound each entry by
$\exp(HE_{\mathrm{bad}})$.  Hadamard's inequality contributes at most
$M^{M/2}$, which gives \eqref{eq:crude-bound}.
\end{proof}

\subsection{Making the errors small}

The choices are made in the following order.  First choose $\Phi$ so
large that the contribution $r\nu/\Phi$ is smaller than any prescribed
positive tolerance.  Next let $m$ tend to infinity.  By
\eqref{eq:parameter-limits} and \eqref{eq:Um-limit},
\[
 \frac{m}{v_0}\to0,
 \qquad \frac K{w_0}\to0,
 \qquad \frac1{v_0}\to0,
 \qquad \alpha_m\to B.
\]
The constants $D_0,C_a,C_b,\xi,d,r$ are fixed.  Hence $m$ may be chosen
so that all terms in \eqref{eq:Ear}, \eqref{eq:Ehol}, and
\eqref{eq:Ebad} not involving $w_i$ are as small as desired and, in
addition,
\begin{equation}\label{eq:soft-gap-finite}
 r\nu(\alpha_m-\theta)-d(1-\theta)>\frac g2.
\end{equation}
Finally, because the interpolation thresholds are centre-independent,
the approximations may be selected successively with all $w_i$ so large
that
\[
 \sum_i\frac1{w_i},
 \qquad
 \frac{1+\log K}{w_*}
\]
are as small as desired.  Once all parameters and centres are fixed,
$H$ tends to infinity through admissible degrees; then
$\delta_H\to0$, $S/H\to0$, and $(\log M)/H\to0$.

\section{Proof of the conjugate-fibre theorem}\label{sec:proof}

Apply \cref{lem:compatible} at the $r$ embeddings in $\Comp$ and
\cref{lem:crude} at the other $d-r$ embeddings.  Substitution in
\eqref{eq:norm-inequality} gives
\begin{equation}\label{eq:final-master}
 0\le
 d(1-\bar\beta_H)-r\nu(\alpha_m-\bar\beta_H)
 +\mathcal E_H,
\end{equation}
where $\mathcal E_H$ is nonnegative.  More explicitly, it is bounded
by the corresponding linear combination of $E_{\mathrm{ar}}$,
$E_{\mathrm{tr}}$, $E_{\mathrm{hol}}$, $E_{\mathrm{bad}}$,
$\delta_H$, $\nu S/H$, and $(\log M)/H$.  The fixed-parameter terms
can be made arbitrarily small by the preceding choices, and the remaining
terms tend to zero with $H$.

Since $r\nu>d$ and $0\le\bar\beta_H\le\theta$,
\begin{align*}
 d(1-\bar\beta_H)-r\nu(\alpha_m-\bar\beta_H)
 &\le d(1-\theta)-r\nu(\alpha_m-\theta)\\
 &<-\frac g2
\end{align*}
by \eqref{eq:soft-gap-finite}.  Taking the fixed errors sufficiently
small and then $H$ sufficiently large contradicts
\eqref{eq:final-master}.

Therefore \eqref{eq:good-approximations} cannot hold for arbitrarily
large denominators when $\nu>2d/r$.  This proves the asserted eventual
lower bound and hence $\mu(\xi)\le2d/r$.  As noted in the introduction,
$\xi$ is transcendental.  When $d=r$---which by rigidity means either
$d=r=1$ or $d=r=2$---Dirichlet's theorem supplies the opposite inequality
$\mu(\xi)\ge2$.  This completes the proof of \cref{thm:main}.

\begin{proposition}[Finite-dimensional barrier of the aggregate estimate]
\label[proposition]{prop:soft-barrier}
Fix $m\ge1$, $\nu\ge2$, and parameters $B,\theta$ with
$0<B<1$ and $B^2<\theta<1$, and put $c=\log2/4$.  Define
\[
 U_m=\left(\frac{cB^m}{\nu}\right)^{1/(m+1)},
 \qquad
 \alpha_m=\frac{m+1}{m+2}U_m,
 \qquad
 \beta_m=\frac{m}{m+2}\theta.
\]
Then
\begin{equation}\label{eq:finite-barrier}
 2\alpha_m<1+\beta_m.
\end{equation}
Consequently, if $r\nu\le2d$, the limiting leading term supplied by the
optimized aggregate estimate satisfies
\begin{equation}\label{eq:finite-barrier-master}
 d(1-\beta_m)-r\nu(\alpha_m-\beta_m)\ge0.
\end{equation}
\end{proposition}

\begin{proof}
Since $c=\log2/4<\nu$, one has
\[
 U_m<B^{m/(m+1)}<\theta^{m/(2m+2)}.
\]
Set $x=\theta^{1/(2m+2)}\in(0,1)$.  Then
\[
 \alpha_m<\frac{m+1}{m+2}x^m,
 \qquad
 \beta_m=\frac{m}{m+2}x^{2m+2}.
\]
The function
\[
 f(x)=mx^{2m+2}-2(m+1)x^m+m+2
\]
satisfies $f(1)=0$ and
\[
 f'(x)=2m(m+1)x^{m-1}(x^{m+2}-1)\le0
 \qquad(0<x\le1).
\]
Hence $f(x)\ge0$, which proves \eqref{eq:finite-barrier}.  If
$\alpha_m\le\beta_m$, then the left side of
\eqref{eq:finite-barrier-master} is positive.  If
$\alpha_m>\beta_m$, then $r\nu\le2d$ and
\eqref{eq:finite-barrier} give
\[
 d(1-\beta_m)-r\nu(\alpha_m-\beta_m)
 \ge d(1+\beta_m-2\alpha_m)\ge0.
\]
\end{proof}

\begin{remark}[Why the scalar threshold is $2d/r$]
Chudnovsky \cite[Section~9]{Chudnovsky2026} derives a limiting
obstruction at $2d$ for a single matching embedding in his parameter
scheme.  Here \cref{lem:row-moment} gives $\bar\beta_H\to\beta_m$, so
\cref{prop:soft-barrier} shows that the bound obtained by retaining only
the total mass in the collision estimate cannot,
for any fixed auxiliary dimension, force a contradiction at or below
$2d/r$.  Conversely, \cref{lem:parameters} produces admissible
parameters for every strict inequality $\nu>2d/r$.  In the limiting
parameter geometry, $B$ may approach $\sqrt\theta$, and
\[
 \frac{1-\theta}{\sqrt\theta-\theta}
 =1+\frac1{\sqrt\theta}\longrightarrow2
 \qquad(\theta\uparrow1).
\]
Thus the factor $2$ comes from the interpolation geometry
$B^2<\theta$, while the factor $d/r$ comes from the scalar
product-formula comparison across conjugate places.  Improvements below
$2d/r$ must use information absent from the aggregate occupancy bound,
such as detailed incidence, cancellation among minors, finite-place
structure, or full-Pl\"ucker arithmetic.
\end{remark}

\begin{remark}[Effectivity]
The theorem is qualitative.  As in \cite{LiuJiangZhang2026}, after the
centres have been selected the analytic contradiction has an explicit
large-degree threshold, but the centre-dependent Serre-vanishing
threshold in the interpolation theorem is not made effective.
\end{remark}

\section{Power saturation and intrinsic complexity}\label{sec:complexity}

\subsection{Minimizing the degree}

Fix one certificate $e^{a\xi}=b$.  For $N\ge1$, put
\begin{equation}\label{eq:power-data-new}
 F_N=\QQ(a,b^N),
 \qquad d_N=[F_N:\QQ],
\end{equation}
and let
\begin{equation}\label{eq:rN-new}
 r_N=\#\left\{\sigma:F_N\hookrightarrow\CC:
 e^{N\sigma(a)\xi}=\sigma(b^N)\right\}.
\end{equation}
Define
\[
 \kappa_N=\frac{d_N}{r_N}.
\]
By \cref{thm:compatible-rigidity,cor:integer-ratio}, each $r_N$ is one
or two and each $\kappa_N$ is a positive integer.

\begin{lemma}[Divisibility monotonicity]\label[lemma]{lem:divisibility}
If $N\mid M$, then
\[
 \boxed{\kappa_M\le\kappa_N.}
\]
\end{lemma}

\begin{proof}
Since $N\mid M$, one has $F_M\subseteq F_N$.  Every compatible
embedding of $F_N$ restricts to a compatible embedding of $F_M$, because
the relation for $N$ can be raised to the power $M/N$.  Each embedding
of $F_M$ has at most $[F_N:F_M]$ extensions to $F_N$.  Hence
\[
 r_N\le [F_N:F_M]r_M.
\]
Together with $d_N=[F_N:F_M]d_M$, this gives
$d_N/r_N\ge d_M/r_M$.
\end{proof}

For an arbitrary certificate $e^{c\xi}=u$, write
\[
 \kappa(c,u;\xi)=
 \frac{[\QQ(c,u):\QQ]}
 {\#\{\sigma:\QQ(c,u)\hookrightarrow\CC:
 e^{\sigma(c)\xi}=\sigma(u)\}}.
\]

\begin{lemma}[Rational roots do not improve the ratio]
\label[lemma]{lem:rational-roots}
Let $e^{c\xi}=u$ be any algebraic exponential certificate.  Then there
is a positive integer $M$ such that
\[
 \boxed{\kappa(c,u;\xi)\ge\kappa_M.}
\]
\end{lemma}

\begin{proof}
By \cref{thm:certificate-line}, $c=qa$ for some
$q\in\QQ^\times$.  Replacing $(c,u)$ by $(-c,u^{-1})$ if necessary
does not change its field or compatible-embedding count, so write
$q=m/n$ with coprime positive integers $m,n$.  Then
\[
 u^n=b^m.
\]
Put
\[
 F'=\QQ(a,u),
 \qquad
 F_m=\QQ(a,b^m)\subseteq F',
\]
and let $r'$ be the number of compatible embeddings of $F'$ for the
certificate $e^{c\xi}=u$.  Every such embedding restricts to a
compatible embedding of $F_m$: raising
$e^{(m/n)\sigma(a)\xi}=\sigma(u)$ to the $n$th power gives
$e^{m\sigma(a)\xi}=\sigma(b^m)$.  Therefore
\[
 r'\le[F':F_m]r_m.
\]
Since $[F':\QQ]=[F':F_m]d_m$, one obtains
\[
 \kappa(c,u;\xi)=\frac{[F':\QQ]}{r'}
 \ge\frac{d_m}{r_m}=\kappa_m.
\]
\end{proof}

\begin{definition}[Exponential certificate complexity]
\label[definition]{def:kappa-exp}
For a real nonzero $\xi$ admitting an algebraic exponential certificate,
set
\[
 \kappa_{\exp}(\xi)=
 \inf_{e^{c\xi}=u}\kappa(c,u;\xi),
\]
where the infimum runs over all $c,u\in\Qbar^\times$.
\end{definition}

\begin{theorem}[Intrinsic power saturation]\label{thm:intrinsic-kappa}
For any fixed certificate $e^{a\xi}=b$,
\[
 \boxed{
 \kappa_{\exp}(\xi)
 =\min_{N\ge1}\kappa_N
 =\lim_{j\to\infty}\kappa_{j!}
 \in\ZZ_{>0}.}
\]
The sequence $\kappa_{j!}$ is eventually constant.  In particular,
the optimum is attained and is independent of the initial certificate.
Moreover,
\[
 \boxed{\mu(\xi)\le2\kappa_{\exp}(\xi).}
\]
\end{theorem}

\begin{proof}
Powers of the fixed certificate are among all certificates, so
$\kappa_{\exp}(\xi)\le\inf_N\kappa_N$.  Conversely,
\cref{lem:rational-roots} shows that every certificate has ratio at
least one of the $\kappa_N$.  Hence equality holds.

By \cref{lem:divisibility}, the positive integers $\kappa_{j!}$ form a
nonincreasing sequence and are therefore eventually constant.  For
every fixed $N$, one has $N\mid j!$ for all sufficiently large $j$, so
the eventual value is at most $\kappa_N$.  It is therefore the global
minimum.  Finally, apply \cref{thm:main} to a power attaining this
minimum.
\end{proof}

If one defines the optimized compatible-fibre density by
\[
 \rho_{\exp}(\xi)=
 \sup_{e^{c\xi}=u}
 \frac{r(c,u;\xi)}{[\QQ(c,u):\QQ]},
\]
then \cref{thm:intrinsic-kappa} says
\begin{equation}\label{eq:density-reciprocal}
 \boxed{\rho_{\exp}(\xi)=\frac1{\kappa_{\exp}(\xi)}.}
\end{equation}
Thus the only possible optimized densities are
$1,1/2,1/3,\ldots$.

\subsection{Computing the least field and the minimizing powers}

We now refine the minimum of the degrees to a least field.  Recall
$K(a,b)$ from the introduction and put $K_N=K(Na,b^N)$.  Take a
normal closure $L$ of $\QQ(a,b)$ and put $G=\Gal(L/\QQ)$.
For each $g\in G$ with $g(a)=\varepsilon_g a$,
$\varepsilon_g\in\{1,-1\}$, define
\[
 \eta_g=\frac{g(b)}{b^{\varepsilon_g}}.
\]
Let $S$ consist of these $g$ for which $\eta_g$ is a root of unity.
Set $m_g=\ord(\eta_g)$ for $g\in S$ and
$M=\lcm_{g\in S}m_g$.  The identity belongs to $S$.

\begin{proof}[Proof of \cref{thm:least}]
First, $K(a,b)\subseteq F$ and $F=K(a,b)(a)$, since $b$ can be
recovered by adding $b+b^{-1}$ to $a(b-b^{-1})/a$ and dividing by two.
An embedding fixing $K(a,b)$ sends $a$ to $\pm a$.  The same expression
for $b$ forces its image to be $b$ or $b^{-1}$, respectively.
Conversely both actions fix the three generators.  By
\cref{thm:compatible-rigidity} these are precisely the compatible
embeddings that occur.  Hence $[F:K(a,b)]=r$, recovering
\cite[Theorem~10.4]{Chudnovsky2026}.

Apply this characterization to $(Na,b^N)$.  For $g\in G$ the required
identities are $g(a)=\varepsilon_g a$ and
$g(b)^N=b^{\varepsilon_g N}$.  Thus
\begin{equation}\label{eq:stabilizers}
 \Gal(L/K_N)=\{g\in S:m_g\mid N\}.
\end{equation}
In particular $S=\Gal(L/K_M)$ is a subgroup.  Galois correspondence
\cite[Theorem~3.17]{MilneFields} gives
\[
 K_M=L^S\subseteq K_N,\qquad K_N=K_{\gcd(N,M)},\qquad
 K_N=K_M\ \Longleftrightarrow\ M\mid N.
\]

It remains to compare a certificate $(c,u)$ that need not lie in $L$.
By \cref{thm:certificate-line}, after replacing $(c,u)$ by
$(-c,u^{-1})$ if necessary, we have $nc=ma$ and $u^n=b^m$ for
positive integers $m,n$.  This replacement preserves $K(c,u)$.
The containment just proved for powers, applied in a normal closure
of $\QQ(c,u)$ using \eqref{eq:stabilizers} with indices $1$ and $n$,
gives $K(nc,u^n)\subseteq K(c,u)$.  Therefore
\[
 K_M\subseteq K_m=K(nc,u^n)\subseteq K(c,u).
\]
Since $K_M$ itself comes from a certificate, it is the least member.
The degree formula and divisibility follow by the tower law.
\end{proof}

\begin{corollary}[A finite test]\label[corollary]{cor:finite-test}
Let $D=[\QQ(b):\QQ]$.  It suffices to test orders up to $2D^4$
in computing $M$.  In particular every certificate of argument degree
$D$ attains its minimum after raising it to the power
$\lcm(1,2,\ldots,2D^4)$.
\end{corollary}

\begin{proof}
For $g\in S$ the root of unity $\eta_g$ lies in $\QQ(b,g(b))$,
of degree at most $D^2$.  Thus Euler's totient satisfies
$\varphi(m_g)\le D^2$ by cyclotomic irreducibility
\cite[Theorem~5.10]{MilneFields}.
For any positive integer $m$,
\[
 \frac{\varphi(m)^2}{m}=
 \prod_{p^e\parallel m}p^{e-2}(p-1)^2\ge\frac12,
\]
since only the factor for $2^1$ can be smaller than one.
This proves $m_g\le 2D^4$.  It suffices to examine the finitely many
embeddings of $\QQ(a,b)$, as each extends to $L$ and the data depend
only on the restriction.
\end{proof}

\begin{remark}[Polynomial torsion order]\label[remark]{rem:dubickas}
For a polynomial $f$ with nonzero roots, Dubickas
\cite[pp.~137--138]{Dubickas2012} defines $T(f)$ as the least power
after which no two distinct powered roots have a root-of-unity
quotient.  Equivalently it is the lcm of the orders of all torsion
quotients of roots.  Let $f$ be the minimal polynomial of $b$ and
$f^*(X)=X^D f(1/X)$.  Each $\eta_g$ in the test is a quotient of
roots of $ff^*$, so $M\mid T(ff^*)$.  In particular,
$\log M=O(\sqrt{D\log(2D)})$ by \cite[Theorem~1]{Dubickas2012}.
For rational $a$ we have $M=T(f)$, taking $T(f)=1$ in degree one.
Indeed every conjugate of $b$ occurs, and any ratio of two conjugates
can be sent by a Galois automorphism to a ratio with denominator $b$
without changing its order.  For general $a$, the condition on $g(a)$
selects the allowed ratios and their signs.  For example, when
$(a,b)=(\sqrt2,1+\sqrt2)$ we have $T(f)=1$ but $M=2$.
These bounds on powers give no effective threshold for the
denominators in rational approximation.
\end{remark}

\begin{proposition}[Every least power occurs]\label[proposition]{prop:any-power}
For each integer $m\ge1$ the certificate
\[
 \xi=\frac{\pi}{2m},\qquad a=i,\qquad b=e^{2\pi i/(4m)}
\]
has $K_\xi=\QQ$ and least minimizing power $M=m$.
\end{proposition}

\begin{proof}
Complex conjugation is a second compatible embedding for every power.
Hence the invariant field $K_N$ is the real subfield of
$\QQ(i,b^N)$ fixed by conjugation.  In particular, $K_N=\QQ$ if and
only if $\QQ(i,b^N)=\QQ(i)$.  The only roots of unity in $\QQ(i)$
are $1,-1,i,-i$, since they must be Gaussian integers of norm one.
Consequently $K_N=\QQ$ if and only if $b^{4N}=1$, or equivalently
$m\mid N$.  Taking $N=m$ gives the least field and proves the claim.
\end{proof}

Here the optimal degree stays equal to one while the first power
attaining it is unbounded.  In the opposite direction,
\cref{cor:all-complexities} gives certificates of arbitrarily large
optimal degree for which $M=1$.

\subsection{Two consequences of power saturation}

\begin{corollary}[Torsion-defect criterion]\label[corollary]{cor:torsion-new}
Let $L$ be a normal closure of $\QQ(a,b)$.  Suppose that for every
embedding $\tau:L\hookrightarrow\CC$ the defect
\[
 \delta_\tau=\frac{e^{\tau(a)\xi}}{\tau(b)}
\]
is a root of unity.  Then
\[
 \boxed{\kappa_{\exp}(\xi)=1,
 \qquad \mu(\xi)=2.}
\]
\end{corollary}

\begin{proof}
Choose $N$ divisible by the orders of the finitely many roots of unity
$\delta_\tau$.  Then
\[
 e^{N\tau(a)\xi}=\tau(b^N)
\]
for every $\tau$.  Every embedding of $F_N=\QQ(a,b^N)$ extends to an
embedding of $L$, so every embedding of $F_N$ is compatible.  Hence
$\kappa_N=1$ and \cref{thm:intrinsic-kappa} applies.
\end{proof}

\begin{remark}[Relation lattices]
Suppose $e^{a_j\xi}=b_j$ for finitely many algebraic certificates.
By \cref{thm:certificate-line}, all $a_j$ are rational multiples of
one coefficient.  Any integer combination with nonzero resulting coefficient
is therefore another rational rescaling, and
\cref{lem:rational-roots} shows that it cannot improve on power
saturation.  Thus no separate relation-lattice optimization is needed.
\end{remark}

\section{Exact scalar complexity one and one-dimensional tori}
\label{sec:classification}

We classify the certificates for which optimizing the scalar bound
alone gives exponent two.  \Cref{thm:exact} applies at every value of
$\kappa_{\exp}$.

\begin{theorem}[Classification of $\kappa_{\exp}=1$]
\label{thm:kappa-one-classification}
Let $\xi\in\RR^\times$ admit an algebraic exponential certificate.  The
following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\kappa_{\exp}(\xi)=1$.
\item Some powered certificate has all of its embeddings compatible.
\item One of the following alternatives holds.
  \begin{enumerate}[label=\textup{(\alph*)}]
  \item There are $\lambda_0\in\QQ^\times$ and
  $\alpha_0\in\QQ_{>0}\setminus\{1\}$ such that
  \[
    \xi=\lambda_0\log\alpha_0.
  \]
  \item There are a quadratic field $E=\QQ(\omega)$ with
  $\omega^2\in\QQ^\times$, its nontrivial automorphism
  $\tau(\omega)=-\omega$, and an element $B\in E^\times$ satisfying
  \[
    \tau(B)=B^{-1},
    \qquad
    e^{2\omega\xi}=B.
  \]
  \end{enumerate}
\end{enumerate}
In alternative \textup{(iii)(b)}, if $B\ne-1$ then
\[
 t=\frac{B-1}{\omega(B+1)}\in\QQ
\]
and, for some $k\in\ZZ$ and a compatible branch of $\arctanh$,
\begin{equation}\label{eq:artanh-parametrization}
 \boxed{
 \xi=\frac1\omega\arctanh(t\omega)
      +\frac{\pi i k}{\omega}.}
\end{equation}
If $B=-1$, then
\begin{equation}\label{eq:torsion-boundary}
 \boxed{
 \xi=\frac{(2k+1)\pi i}{2\omega}}
 \qquad(k\in\ZZ).
\end{equation}
Every number in the theorem has irrationality exponent two.
\end{theorem}

\begin{proof}
The equivalence of \textup{(i)} and \textup{(ii)} follows from the
attainment statement in \cref{thm:intrinsic-kappa}.  Assume
\textup{(ii)}, and choose a powered certificate
\[
 e^{A\xi}=B,
 \qquad
 F=\QQ(A,B),
\]
with every embedding compatible.  By
\cref{thm:compatible-rigidity}, $[F:\QQ]\le2$.

If $F=\QQ$, then $A,B\in\QQ^\times$.  Since $A$ and $\xi$ are real,
$B=e^{A\xi}$ is positive, and $B\ne1$.  Thus
\[
 \xi=A^{-1}\log B,
\]
which is alternative \textup{(iii)(a)}.

Suppose $[F:\QQ]=2$, and let $\tau$ be its nontrivial automorphism.
Compatibility and \cref{thm:compatible-rigidity} give
\[
 \tau(A)=-A,
 \qquad
 \tau(B)=B^{-1}.
\]
Put $\omega=A/2$.  Then $\omega\notin\QQ$,
$F=\QQ(\omega)$, and $\omega^2\in\QQ^\times$.  This is alternative
\textup{(iii)(b)}.

If $B\ne-1$, define $t$ by the displayed formula.  Direct calculation
using $\tau(\omega)=-\omega$ and $\tau(B)=B^{-1}$ gives
$\tau(t)=t$, hence $t\in\QQ$.  Solving for $B$ yields
\[
 B=\frac{1+t\omega}{1-t\omega}.
\]
Since $e^{2\omega\xi}=B$, the logarithms of the two sides differ by
$2\pi i k$, which gives \eqref{eq:artanh-parametrization}.  If $B=-1$,
then $2\omega\xi=(2k+1)\pi i$, giving
\eqref{eq:torsion-boundary}.

Conversely, alternative \textup{(iii)(a)} gives the rational
certificate $e^{\xi/\lambda_0}=\alpha_0$.  In alternative \textup{(iii)(b)}, the
identity and $\tau$ are both compatible with the certificate
$e^{2\omega\xi}=B$.  Hence $\kappa_{\exp}(\xi)=1$ in either case.
The exponent-two conclusion now follows from
\cref{thm:intrinsic-kappa} and Dirichlet's theorem.
\end{proof}

\begin{remark}[Torus interpretation]
Alternative \textup{(iii)(a)} is the split torus $\Gm$.  Alternative
\textup{(iii)(b)} is the quadratic norm-one torus
$\operatorname{Res}^{1}_{E/\QQ}\Gm$; the parameter
$B=(1+t\omega)/(1-t\omega)$ is its Cayley parametrization away from
$B=-1$.  Thus scalar complexity one is exactly the locus of nonzero real
logarithm coordinates of $\QQ$-rational points on one-dimensional
$\QQ$-tori.  Indeed, the character lattice has rank one, so the
Galois action takes values in $\{\pm1\}$.  The trivial action gives
the split torus, and a nontrivial action gives the norm-one torus of
the quadratic field cut out by the character
\cite[Chapter~12, Sections~d--e]{Milne2017}.
\end{remark}

\begin{corollary}[Quadratic artanh family]
\label[corollary]{cor:quadratic-artanh}
Let $D\in\QQ^\times$, $k\in\ZZ$ and $t\in\QQ$ with $1-t^2D\ne0$.  Choose a branch for which
\[
 \xi=\frac1{\sqrt D}\arctanh(t\sqrt D)
      +\frac{\pi i k}{\sqrt D}
\]
is real and nonzero.  Then
\[
 \boxed{\mu(\xi)=2.}
\]
The torsion boundary
\[
 \xi=\frac{(2k+1)\pi i}{2\sqrt D}
\]
is included as well whenever it is real and nonzero.
\end{corollary}

\begin{proof}
If $\sqrt D\in\QQ$, the value is a rational multiple of a logarithm of
a positive rational number.  Otherwise apply
\cref{thm:kappa-one-classification} with
$\omega=\sqrt D$ and
$B=(1+t\sqrt D)/(1-t\sqrt D)$, or $B=-1$ at the boundary.
\end{proof}

For $D>0$, the principal real branch has $k=0$ and
$|t|\sqrt D<1$.  Taking $D=1$ and
$t=(\alpha_0-1)/(\alpha_0+1)$ shows that, up to the rational factor $2$, the
family contains every $\log\alpha_0$ with
$\alpha_0\in\QQ_{>0}\setminus\{1\}$.  For $D=-s<0$,
\[
 \frac1{\sqrt D}\arctanh(t\sqrt D)
 =\frac1{\sqrt s}\arctan(t\sqrt s),
\]
so it contains rational arctangents.  Its period boundary contains the
square-root rescalings of $\pi$.

\begin{corollary}[Concrete exact-two values]\label[corollary]{cor:concrete-values}
For every integer $k\ge2$,
\[
 \mu\!\left(\arctan\frac1k\right)=2,
 \qquad
 \mu\!\left(\frac\pi{\sqrt3}\right)=2,
\]
and
\[
 \boxed{
 \mu\!\left(
  \sqrt{2k-1}\,
  \arctan\frac{\sqrt{2k-1}}{k-1}
 \right)=2.}
\]
\end{corollary}

\begin{proof}
The first assertion is the case $D=-1$, $t=1/k$.  For the second, take
$D=-3$, $t=1$ and multiply the resulting number
$\pi/(3\sqrt3)$ by $3$.  For the last, put
$s=2k-1$ and $t=1/(k-1)$ in the negative-$D$ form above, then multiply
by the rational number $s$.  Irrationality exponent is invariant under
nonzero rational scaling.
\end{proof}

\begin{corollary}[Quadratic norm-one elements]
\label[corollary]{cor:quadratic-norm-one}
Let $D>0$ be rational and nonsquare, $E=\QQ(\sqrt D)$, and let
$u\in E^\times$ satisfy
\[
 u>0,
 \qquad u\ne1,
 \qquad \Nm_{E/\QQ}(u)=1.
\]
Then
\[
 \boxed{
 \mu\left(\frac{\log u}{\sqrt D}\right)=2.}
\]
If $\Nm_{E/\QQ}(u)=-1$, the same conclusion follows after squaring the
certificate.
\end{corollary}

\begin{proof}
The nontrivial automorphism sends $\sqrt D$ to $-\sqrt D$ and $u$ to
$u^{-1}$.  Apply \cref{thm:kappa-one-classification}; for norm $-1$,
use $u^2$.
\end{proof}

\section{Scalar complexity and the exact exponent}\label{sec:applications}

Each certificate below gives two conclusions.  Its field and compatible
embeddings determine a scalar upper bound via \cref{thm:main}.
Independently, \cref{thm:exact} determines the exponent itself.

\subsection{Positive algebraic logarithms}

For positive algebraic $\alpha\ne1$, Brown
\cite[Proposition~5.1]{Brown2026} gives the bound
$2[\QQ(\alpha):\QQ]$.  Chudnovsky explicitly minimizes this bound over
positive powers \cite[Theorem~4.1 and p.~27]{Chudnovsky2026}.
The next theorem identifies the same minimum when all algebraic
exponential certificates are allowed.  The rational-power case also
follows from \cite[Corollary~13]{LiuJiangZhang2026}.

For $\alpha\in\Qbar_{>0}\setminus\{1\}$, define
\begin{equation}\label{eq:power-degree-new}
 d_{\mathrm{pow}}(\alpha)=
 \min_{N\ge1}[\QQ(\alpha^N):\QQ].
\end{equation}

\begin{theorem}[Exact scalar complexity of an algebraic logarithm]
\label{thm:alglog-complexity}
For every positive algebraic $\alpha\ne1$,
\[
 \boxed{
 \kappa_{\exp}(\log\alpha)=d_{\mathrm{pow}}(\alpha)}
\]
and consequently
\[
 \boxed{
 \mu(\log\alpha)\le2d_{\mathrm{pow}}(\alpha).}
\]
The actual value is $\mu(\log\alpha)=2$ for every such $\alpha$.
\end{theorem}

\begin{proof}
Use the initial certificate $e^{\log\alpha}=\alpha$.  For its $N$th
power, the coefficient $N$ is rational and
$F_N=\QQ(\alpha^N)$.  A compatible embedding must satisfy
\[
 \sigma(\alpha^N)=e^{N\log\alpha}=\alpha^N,
\]
so it fixes the generator of $F_N$ and is the identity.  Thus $r_N=1$
and $\kappa_N=[\QQ(\alpha^N):\QQ]$.  Apply
\cref{thm:intrinsic-kappa}.  The same initial certificate gives
the equality by \cref{thm:exact}.
\end{proof}

\begin{remark}[Algebraic rescaling]\label[remark]{rem:rescaling}
Let $x=\log(1+\sqrt2)$.  The conjugate $1-\sqrt2$ has smaller
absolute value, so no positive power of $1+\sqrt2$ is rational.
Hence $\kappa_{\exp}(x)=2$.  In contrast,
$\sqrt2\,x=\log(3+2\sqrt2)/\sqrt2$ has complexity one by
\cref{thm:kappa-one-classification}, since $3+2\sqrt2$ has norm one.
Thus the two optimized scalar bounds are $4$ and $2$, respectively,
although $\mu(x)=\mu(\sqrt2\,x)=2$.
\end{remark}

This minimum also occurs as the radical-reduced degree in
\cite[Definition~3.1]{Eriksson2026}.  Its Galois description below
uses the classical criterion for a drop in degree under powering
\cite[Section~1]{Dubickas2017}.

\begin{proposition}[Conjugates modulo torsion]\label[proposition]{prop:power-degree-galois}
Let $L$ be a normal closure of $\QQ(\alpha)$, put
$G=\Gal(L/\QQ)$, and define
\[
 H_\alpha=
 \left\{g\in G:
 \frac{g(\alpha)}{\alpha}\text{ is a root of unity}\right\}.
\]
Then $H_\alpha$ is a subgroup of $G$ and
\[
 \boxed{d_{\mathrm{pow}}(\alpha)=[G:H_\alpha].}
\]
\end{proposition}

\begin{proof}
The root-of-unity condition is preserved under products and inverses,
so $H_\alpha$ is a subgroup.  Choose $N$ divisible by the orders of all
root-of-unity ratios $g(\alpha)/\alpha$ with $g\in H_\alpha$.  Then
$H_\alpha$ fixes $\alpha^N$.  Conversely, if $g(\alpha^N)=\alpha^N$,
then $g(\alpha)/\alpha$ is an $N$th root of unity, so
$g\in H_\alpha$.  Thus
$H_\alpha=\Gal(L/\QQ(\alpha^N))$, and
$[\QQ(\alpha^N):\QQ]=[G:H_\alpha]$.  This value is minimal over all
powers.
\end{proof}

\begin{corollary}[Every scalar complexity occurs]\label[corollary]{cor:all-complexities}
For each integer $n\ge1$, let $x_n=\log(1+2^{1/n})$.  Then
\[
 \boxed{\kappa_{\exp}(x_n)=n,\qquad \mu(x_n)=2.}
\]
\end{corollary}

\begin{proof}
Put $u=2^{1/n}$ and $\alpha=1+u$.  Eisenstein's criterion at $2$
applied to $X^n-2$ \cite[Proposition~1.16]{MilneFields} gives $[\QQ(\alpha):\QQ]=n$.  Each conjugate other than $\alpha$
has the form $1+\zeta u$ with $\zeta^n=1$ and $\zeta\ne1$, and
$|1+\zeta u|<1+u$ by strict triangle inequality.  Thus $H_\alpha$
in \cref{prop:power-degree-galois} is exactly the stabilizer of
$\alpha$.  Its index is $n$, so \cref{thm:alglog-complexity}
gives both assertions.  The certificate $(1,\alpha)$ already has
$d/r=n$, hence its least minimizing power is $1$.
\end{proof}

\subsection{Relative norm-one fibres}

\begin{theorem}[Relative norm-one bound]\label{thm:relative-norm-one}
Let $E$ be a number field, let $\omega,t\in\Qbar$ satisfy
\[
 E=\QQ(\omega^2,t),
 \qquad
 \omega\notin E,
\]
and assume $1-t\omega\ne0$.  Put
\[
 u=\frac{1+t\omega}{1-t\omega}.
\]
Suppose
\[
 \xi=\frac1\omega\arctanh(t\omega)
\]
is real and nonzero for a chosen branch.  Then, with
$F=\QQ(\omega,u)$,
\[
 \boxed{
 \mu(\xi)=2,\qquad
 2\kappa_{\exp}(\xi)=\min_{N\ge1}[\QQ(\omega,u^N):\QQ]
 \le [F:\QQ]\le2[E:\QQ].}
\]
\end{theorem}

\begin{proof}
The extension $E(\omega)/E$ is quadratic with involution
$\tau(\omega)=-\omega$.  Since $t\in E$,
\[
 \tau(u)=u^{-1}.
\]
For each $N\ge1$ the restriction of $\tau$ to $\QQ(\omega,u^N)$
is a nontrivial compatible embedding for $e^{2N\omega\xi}=u^N$.
Thus $r_N=2$ by \cref{thm:compatible-rigidity}.  Apply
\cref{thm:intrinsic-kappa} and take $N=1$ for the upper bound,
using $F\subseteq E(\omega)$.  The exponent follows from
\cref{thm:exact}.
\end{proof}

The rational quadratic-artanh family is the case $E=\QQ$.
With $\omega=\sqrt[4]{2}$ and $t\in\QQ$ satisfying
$0<|t|<2^{-1/4}$, the displayed degree estimate gives $4$, while
\[
 \mu\left(
 \frac1{\sqrt[4]{2}}\arctanh(t\sqrt[4]{2})
 \right)=2.
\]

\subsection{\texorpdfstring{Algebraic multiples of $\pi$}{Algebraic multiples of pi}}

\begin{corollary}\label[corollary]{cor:algebraic-pi}
For every nonzero real algebraic number $\lambda$,
\[
 \boxed{
 \mu(\lambda\pi)=2,\qquad
 \kappa_{\exp}(\lambda\pi)=[\QQ(\lambda^2):\QQ].}
\]
In particular, the optimized scalar bound for $2^{1/3}\pi$ is $6$.
\end{corollary}

\begin{proof}
The certificate $e^{(i/\lambda)(\lambda\pi)}=-1$ gives the
exponent by \cref{thm:exact}.  All powers have the same field
$F=\QQ(i/\lambda)$ and two compatible embeddings, the identity
and complex conjugation.  Since $(i/\lambda)^2=-1/\lambda^2$ and
$i/\lambda$ is nonreal, $F$ is quadratic over $\QQ(\lambda^2)$.
Hence \cref{thm:intrinsic-kappa} gives
\[
 2\kappa_{\exp}(\lambda\pi)=[F:\QQ]
 =2[\QQ(\lambda^2):\QQ]\le 2[\QQ(\lambda):\QQ].
\]
For $\lambda=2^{1/3}$ we have $\lambda=(\lambda^2)^2/2$, so the
degree of $\lambda^2$ is three.
\end{proof}

\subsection{Arguments of algebraic numbers}

\begin{corollary}\label[corollary]{cor:algebraic-arguments}
Let $z\in\Qbar^\times$, and let $\vartheta\in\RR^\times$ be an argument
of $z$.  Put
\[
 \beta=\frac z{\overline z}.
\]
Then
\[
 \boxed{
 \mu(\vartheta)=2,\qquad
 2\kappa_{\exp}(\vartheta)=
 \min_{N\ge1}[\QQ(i,\beta^N):\QQ].}
\]
In particular, for every nonzero real algebraic $\alpha$,
\[
 \mu(\arctan\alpha)=2,\qquad
 \kappa_{\exp}(\arctan\alpha)\le[\QQ(\alpha):\QQ].
\]
\end{corollary}

\begin{proof}
The certificate $e^{2i\vartheta}=\beta$ gives $\mu(\vartheta)=2$
by \cref{thm:exact}.  Complex conjugation sends $2Ni$ to $-2Ni$
and $\beta^N$ to $\beta^{-N}$, so $r_N=2$ for every $N\ge1$.
Now apply \cref{thm:intrinsic-kappa}.  For $\vartheta=\arctan\alpha$,
take $z=1+i\alpha$ and use $\QQ(i,\beta)\subseteq\QQ(i,\alpha)$.
\end{proof}

\subsection{Rational projective invariance}

\begin{proposition}[$\PGL_2(\QQ)$-invariance]\label[proposition]{prop:pgl-invariance}
Let $x$ be irrational and let
\[
 g(X)=\frac{AX+B}{CX+D}\in\PGL_2(\QQ)
\]
be defined at $x$.  Then
\[
 \boxed{\mu(g(x))=\mu(x).}
\]
\end{proposition}

\begin{proof}
After multiplying the coefficients by a common denominator, assume
$A,B,C,D\in\ZZ$.  For a rational $p/q$ tending to $x$,
\[
 g(x)-g(p/q)
 =\frac{(AD-BC)(x-p/q)}
 {(Cx+D)(Cp/q+D)}.
\]
The two denominator factors stay bounded above and away from zero.  The
rational number
\[
 g(p/q)=\frac{Ap+Bq}{Cp+Dq}
\]
has reduced denominator $O(q)$.  Hence approximations to $x$ of every
exponent $\nu$ yield approximations to $g(x)$ of every smaller exponent.
Thus $\mu(g(x))\ge\mu(x)$.  Applying the same argument to $g^{-1}$ gives
the reverse inequality.
\end{proof}

For the transcendental real numbers $x$ in \cref{thm:exact,cor:linear-forms},
we may even take $g$ with real algebraic coefficients and nonzero
determinant.  Indeed, $g(x)\in\mathcal P\cap\RR$ by field closure,
and $g(x)$ is transcendental since otherwise $x=g^{-1}(g(x))$ would
be algebraic.  Thus $\mu(g(x))=2$ by \eqref{eq:period-input}.

\section{What remains for the determinant method}\label{sec:directions}

\Cref{cor:all-complexities} gives examples where the optimized
scalar estimate is arbitrarily far from the true exponent.
\Cref{prop:soft-barrier} explains the loss for this particular
estimate.  The following questions concern the proof method and
effectivity.

\subsection{Arithmetic of maximal minors}

Can the interpolation argument recover exponent two by estimating the
maximal minors together?  \Cref{cor:plucker-analytic} bounds every
maximal minor at each compatible place and hence bounds any fixed norm
of the full Pl\"ucker vector.  To exploit this simultaneous smallness,
one would need an arithmetic argument that avoids paying for every
incompatible conjugate separately.  A projective height estimate in
the spirit of the Subspace Theorem \cite{Schmidt1980,Schmidt1989} would have to
produce a functional relation excluded by the moving-centre
interpolation theorem.  The curve-period argument in
\cref{thm:exact} bypasses this question.

\subsection{Near-compatible powers}

For each embedding $\tau$ of a normal closure of $\QQ(a,b)$ put
$\delta_\tau=e^{\tau(a)\xi}/\tau(b)$.  When all the defects are roots
of unity, \cref{cor:torsion-new} gives the stronger structural
conclusion $\kappa_{\exp}(\xi)=1$.

The weaker condition $|\delta_\tau|=1$ for all $\tau$ can hold at
higher complexity.  Take $\lambda=1+\sqrt2$, $\xi=\lambda\pi$,
$a=i/\lambda$ and $b=-1$.  All conjugates of $a$ are purely imaginary,
so every defect has modulus one.  Yet $\lambda^2=3+2\sqrt2$ gives
$\kappa_{\exp}(\xi)=2$ by \cref{cor:algebraic-pi}.

For unitary defects, simultaneous recurrence gives powers for which
all $\delta_\tau^N$ approach $1$.  The determinant also amplifies
the discrepancy through $K$ and $H$.  It remains to quantify the
accuracy needed as the power and the interpolation scale vary together.
The exponent itself already follows from \cref{thm:exact}.

\subsection{Effectivity of the geometric input}

\begin{conjecture}[Effective special-centre interpolation]
\label[conjecture]{conj:effective-interpolation}
Under the hypotheses of \cref{thm:MI}, for $a,b\in\Qbar^\times$,
rational $x_1,\ldots,x_m$, and centres
\[
 y_j=b^j,
 \qquad
 c_{ji}=ja x_i,
 \qquad 0\le j<K,
\]
the eventual surjectivity threshold in \cref{thm:MI} is bounded
effectively in terms of the weights, $m$, $K$, the algebraic degrees, and
the logarithmic Weil heights of $a,b,x_1,\ldots,x_m$.
\end{conjecture}

Such a result would make the geometric part of the determinant argument
quantitative and would be an essential input for near-compatible powers
or explicit finite-place estimates.  It would also isolate whether the
remaining ineffectivity is intrinsic to the selection of rational
approximants or only to the present use of Serre vanishing.

\section*{Acknowledgments and provenance}

We thank Eric Naslund for highlighting the quadratic family
\cite{Naslund2026}.  The October draft \cite{LongOctober} contains
the scalar determinant argument and classification.  Chudnovsky
\cite[Section~10]{Chudnovsky2026} gives the fixed-certificate bound
and invariant field.  The least field and the criterion for minimizing
powers in \cref{sec:complexity} concern the full set of certificates.

The geometric interpolation theorem and the analytic row-translation
and Taylor-collision estimates used here are those of Liu--Jiang--Zhang
\cite{LiuJiangZhang2026}, building on the interpolation-determinant
method of Laurent \cite{Laurent1991,Laurent2000} and the proof for
$\pi$ in \cite{OpenAI2026}.  Brown independently obtained the
rational-logarithm theorem and a general-fibre interpolation theorem
under a global fibre-count condition, together with a Lean~4
formalization of the rational theorem, and recorded the real-algebraic
degree bound \cite{Brown2026}.  Litsey's mixed-determinant perturbation
argument for Catalan's constant provides related contemporary context
for continuous defect optimization \cite{Litsey2026}.  The present
paper combines the Liu--Jiang--Zhang approximation and collision
penalties by the convex optimization of
\cref{lem:collision-energy}.  We use the product formula to compare
compatible and incompatible conjugate fibres.

This revision uses OpenAI's theorem
\eqref{eq:period-input} and its logarithm construction
\cite{OpenAIPeriods} for the exact exponent.  The scalar proof in
Sections~\ref{sec:rigidity}--\ref{sec:classification} is independent
of that input.

Christopher D. Long directed the revision.  OpenAI Codex developed
the least-field argument and examples, drafted the revised text and
assisted with the literature and proof checks.  This manuscript has
not been formally verified.

\clearpage
\renewcommand*{\bibfont}{\small}
\setlength{\bibitemsep}{3pt}
\printbibliography

\end{document}